\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\Qb}{\overline{\mathbf Q}}
\newcommand{\B}{\mathrm B}\newcommand{\dR}{\mathrm{dR}}
\DeclareMathOperator{\Aut}{Aut}\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Lie}{Lie}\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\gr}{gr}\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\im}{im}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/algebraic-cycles-and-motives-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\hypersetup{pdftitle={Grothendieck's strong transcendence prediction: a dimension formula and elliptic counterexamples},pdfauthor={}}
\title{Grothendieck's strong transcendence prediction:\\a dimension formula and elliptic counterexamples\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{Version 2, 3 December 2026\\Prepared 1 December; reviewed 2 December 2026\\Version 1: 30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's Montpellier notes ask whether maximal transcendence degrees hold for the triangle joining Betti, de Rham and Hodge realizations. We prove that five of these predictions fail for a non-CM elliptic curve over the rationals. For a finite direct sum of pure motivated motives, we compute the six algebraic image dimensions of the comparison triangle from the motivic Galois group of the motive together with its complex conjugate. The normal kernel of one projection measures how much the canonical Hodge splitting can add to the ordinary periods. These dimensions give unconditional upper bounds, including relative bounds at nongeneric comparison points; they become equalities under period genericity for the joint motive. An explicit elliptic curve over $\Q(i)$ shows that the splitting can add no transcendence even when there is no real model.
\end{abstract}
\tableofcontents

\section{Results and their proofs in outline}
This paper belongs to the series \emph{Cohomology and motives, I: motives, algebraic cycles and periods}. It answers a question in Grothendieck's Montpellier notes by separating the ordinary period comparison from the extra information in its Hodge splitting.

On handwritten page 10 of cote 18, scan 011, Grothendieck asks whether the field generated by the comparison and the canonical Hodge splitting has transcendence degree $g+u$, where $g$ is the motivic group dimension and $u$ is the dimension of its Hodge unipotent radical \cite[cote 18, scan 011, handwritten p.~10]{Grothendieck}. The same page records the implied degrees of the other arrows, the Hodge filtration and its bigrading. We refer to this proposed list as the \emph{strong transcendence prediction}. It is stronger than genericity of the ordinary comparison point.

A motive with a real model gives an immediate obstruction: rational real Frobenius reconstructs the conjugate Hodge filtration from the original filtration. The Hodge splitting therefore belongs to the ordinary period field. Theorem~\ref{thm-period-real} makes the obstruction explicit. Theorem~\ref{thm-period-dimensions} measures it for a general algebraic field, where the motive need not have a real model. It also identifies the exact additional group condition under which the proposed list follows from period genericity.

\subsection{The comparison data}
Fix an algebraic subfield $k\subset\C$, with its indicated embedding. Let $M$ be a finite direct sum of pure motives with rational coefficients in Andr\'e's motivated category. This category is semisimple, graded, polarizable and Tannakian \cite[Theorem 0.4, p.~8; \S4.6, pp.~24--25]{Andre}. Thus we do not assume the standard conjectures on algebraic cycles. The word \emph{motivated} specifies the category throughout.

On the tensor category generated by $M$, write $V$ for the rational Betti fibre functor, $D$ for the de Rham fibre functor, and $H=\gr_FD$ for the associated graded of the Hodge filtration. The weight-$n$ piece $\gr_F^pD$ has bidegree $(p,n-p)$. Define
\[
 \alpha:V_\C\longrightarrow D_\C,\qquad
 \beta:D_\C\longrightarrow H_\C,\qquad
 \gamma=(\beta\alpha)^{-1}.
\]
Here $\alpha$ is the comparison and $\beta$ sends each Hodge summand to its image in the associated graded. In particular $\gr_F\beta=1$; arbitrary rescaling of the graded pieces is not allowed. Let $\phi$ and $\psi$ be the Hodge filtration and Hodge bigrading on $V_\C$, respectively. We use coordinate fields in algebraic bases, or residue fields in the relevant flag varieties, and put $K=k(\alpha,\beta)$. Algebraic changes of basis do not change transcendence degrees.

For group calculations make the algebraic base extension to $\Qb$. Let $G$ be the Betti motivic Galois group of the tensor category generated by $M_{\Qb}$. The Hodge cocharacter $\mu$ and the central weight cocharacter $w$ give opposite parabolics and their common Levi subgroup:
\[
 B=P_G(\mu),\quad B^-=P_G(w\mu^{-1}),\quad
 L=Z_G(\mu),\quad U=R_u(B).
\]
The parabolic convention assigns nonnegative cocharacter weights to its Lie algebra. Write
\[
 g=\dim G,\quad b=\dim B,\quad l=\dim L,\quad u=\dim U;
 \qquad g=l+2u,\quad b=l+u.
\]
Let $c$ denote complex conjugation and set $N=M_{\Qb}\oplus c^*M_{\Qb}$. Conjugation identifies the two rational Betti spaces and thereby identifies their groups with $G$. The joint group is a closed subgroup
\[
 J\subset G\times G
\]
with surjective projections. Write $N_2=\ker(J\to G)$ for the kernel of the first projection, viewed as a normal subgroup of the second factor, and set
\[
                   v=\dim N_2-\dim(N_2\cap B^-).
\]
These definitions do not assume connectedness. Dimensions depend on identity components. Write $T_0$ for the geometric component of the joint comparison torsor containing its comparison point. Section~\ref{sec-period-construction} constructs on a nonempty open subset of $T_0$ the six maps named by the corresponding comparison data.

\begin{mainthm}[Comparison image dimensions]\label{thm-period-dimensions}
Under these hypotheses, $0\le v\le u$. The image closures of the maps $\alpha,\beta,\gamma,\phi,\psi,(\alpha,\beta)$ on $T_0$ have dimensions
\[
\begin{array}{c|rrrrrr}
\text{map}&\alpha&\beta&\gamma&\phi&\psi&(\alpha,\beta)\\ \hline
\text{dimension}&g&u&b+v&u&u+v&g+v.
\end{array}
\]
At the comparison point one has the following bounds; the last column records Grothendieck's strong prediction in the same normalization.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Field or extension&Proved upper bound&Strong prediction\\
\midrule
$k(\alpha)/k$&$g$&$g$\\
$k(\beta)/k$&$u$&$u$\\
$k(\gamma)/k$&$b+v$&$g$\\
$\Q(\phi)/\Q$&$u$&$u$\\
$\Q(\psi)/\Q$&$u+v$&$2u$\\
$K/k$&$g+v$&$g+u$\\
$K/k(\alpha)$&$v$&$u$\\
$K/k(\beta)$&$b+v$&$g$\\
$K/k(\gamma)$&$u$&$u$\\
\bottomrule
\end{tabular}
\end{center}
Every bound is an equality if the comparison point of $N$ is Zariski generic over $\Qb$ in $T_0$. Under this hypothesis the entire strong prediction holds exactly when $v=u$. If $v<u$, its five strictly larger entries are false without any period conjecture.
\end{mainthm}

The genericity hypothesis is an arithmetic assertion about one specified motive. The theorem proves the image dimensions unconditionally; it does not prove genericity. For geometric motives the usual algebraic-cycle period conjecture implies this motivated genericity through the inclusions of comparison closures and period torsors in Bost--Charles \cite[Corollary 2.11 and Conjecture 2.12, pp.~11--12]{BostCharles}.

\begin{mainthm}[Real models and an elliptic counterexample]\label{thm-period-real}
If $M_{\Qb}\simeq c^*M_{\Qb}$ as motivated motives, then $v=0$. If $M$ has a model over a real algebraic field, enlarge the ground field to contain a field of definition of that real model, and transport its real Frobenius to the indicated realization. Then
\[
 K=k(\alpha),\qquad \Q(\psi)=\Q(\phi).
\]
For $M=h^1(E)$ with
\[
                   E:\ y^2=x^3-x+1\quad\text{over }\Q,
\]
one has $(g,b,u,v)=(4,3,1,0)$. In the order $k(\gamma)/k$, $\Q(\psi)/\Q$, $K/k$, $K/k(\alpha)$ and $K/k(\beta)$, the proved bounds are $3,1,4,0,3$, whereas the strong prediction gives $4,2,5,1,4$.
\end{mainthm}

Thus the strong prediction cannot serve as an unrestricted extension of the ordinary period conjecture. The dimension deficit is exactly the contribution of noncentral Hodge weights in a common motivic quotient with the conjugate motive. Corollary~\ref{cor-period-central} gives that equivalent group formulation. Proposition~\ref{prop-period-nonreal} shows that the deficit is not merely a consequence of real descent.

\subsection{Proof overview}
The difficulty is to keep the two conjugate filtrations tied to a single algebraic parameter space. If they were varied independently, one would obtain the larger dimensions in the proposed table.

\begin{enumerate}
\item The comparison torsor of $M\oplus c^*M$ varies both comparisons while preserving all their common motivated tensors. On the open set of opposed flags their intersections recover the canonical bigrading and splitter (Section~\ref{sec-period-construction}). Purity is used for opposition.
\item The joint Hodge cocharacter gives a parabolic of $J$ surjecting onto $B$. Its kernel has dimension $\dim(N_2\cap B^-)$ (Lemma~\ref{lem-period-parabolic}). Reductivity pairs the positive and negative Hodge weights.
\item Stabilizers of the bigrading, inverse composite and comparison--splitting pair give the six dimensions. The normalized splitter varies freely along each inverse-composite fibre (Proposition~\ref{prop-period-images}).
\item Relative transcendence bounds require every relevant fibre, not only the generic fibre. Normality of $N_2$ gives their constant dimension, and constructible images give the bound at the actual comparison point (Lemma~\ref{lem-period-uniform-fibres}). Real Frobenius then gives the unconditional equalities in Theorem~\ref{thm-period-real}.
\end{enumerate}

\subsection{Known results and the contribution here}
The Tannakian torsor formalism and the semisimplicity of motivated motives are established results, cited where used. Brown and Dupont transport real Frobenius to de Rham cohomology and describe the resulting single-valued comparison \cite[Definition 2.6 and Proposition 2.9, pp.~10--11]{BrownDupont}. Their Remark 2.14, p.~16, already computes its group-theoretic fibres and explains how period genericity turns image equations into relations among its values. Their rank-two calculation in \S2.10 is a close antecedent of the real-matrix illustration below.

The contribution here is the six-entry image-dimension formula for the normalized Hodge triangle, with the normal kernel of the joint motive accounting for conjugate dependence, the uniform relative bounds, and its application to the precise list in cote 18. Neither the real-Frobenius construction nor the orbit-image method is claimed as new. The elliptic example uses the classical integrality of CM $j$-invariants \cite[Corollaries 12.15--12.16, p.~125]{MilneMF}. No claim of priority is made beyond the stated comparison with these sources.

Recent functional transcendence results concern a different genericity problem. Bakker and Tsimerman prove a geometric Andr\'e--Grothendieck inequality for motives over complex function fields \cite[Theorem 1.3; \S1.1.4]{BakkerTsimerman}. That theorem controls period functions and relative motivic groups. It does not provide the numerical genericity assumption for a fixed motive over an algebraic number field used in Theorem~\ref{thm-period-dimensions}.

\subsection{Method}
The proofs below are ordinary mathematical arguments. They have been read against the stated hypotheses and subjected to an independent re-proof of the main statements by a separate instance of the same model, as detailed in the records at \href{\recordurl}{the permanent records hub}. Exact rational identities in the elliptic examples have also been recomputed. These are model checks, not human verification or formal proof certificates.

\section{The comparison triangle as algebraic geometry}\label{sec-period-construction}
This section constructs the parameter spaces and explains why complex conjugation must be included in the algebraic object controlling the splitting.

\subsection{Normalized splittings}
Let $\mathcal C$ be the tensor category generated by $M$. Strictness of morphisms of pure Hodge structures makes $H=\gr_FD$ an exact tensor fibre functor. Let
\[
 P=\Isom^{\otimes}(V_k,D),\qquad
 P''=\Isom^{\otimes}(H,V_k).
\]
Let $Q$ be the space of tensor isomorphisms $s:D\to H$ preserving the filtration and inducing the identity on its associated graded. In the de Rham form of the group, write
\[
 B_D=\Aut^{\otimes}(D,F),\qquad
 U_D=\ker(B_D\to\Aut^{\otimes}(H)).
\]
Then $Q$ is a $U_D$-torsor. Indeed, for $s_1,s_2\in Q$, the quotient $s_2^{-1}s_1$ is in $U_D$, uniquely, and every element of $U_D$ gives another splitting by composition. Existence after algebraic closure follows by choosing a Levi subgroup of the parabolic $B_D$. Thus $\dim Q=u$.

Over an algebraic closure, the spaces of filtrations and bigradings of the given tensor type are $G/B$ and $G/L$. If the type is not defined over $\Q$, one first works over its number field of definition, or takes the finite union of its conjugates. These two choices have the same transcendence dimensions. The morphism
\[
                       G/L\longrightarrow G/B
\]
has fibre $B/L$, a torsor under the unipotent radical of the stabilizer of the chosen flag. The unipotent group varies with the flag; no fixed subgroup of $G$ is required to act on every fibre.

The Lie algebra of $G$ decomposes into $\mu$-weight spaces. Its nonzero weights occur in pairs of opposite weights because $G^0$ is reductive. The zero-weight subspace is $\Lie L$. Choosing the parabolic convention for which nonnegative weights give $B$, the positive-weight spaces form $\Lie U$. Consequently $g=l+2u$, $b=l+u$, and $\dim(G/B)=u$. Components of $G$ are finite in number and do not change these dimensions.

\begin{proposition}[Normalization and forgetting a bigrading]\label{prop-period-no-section}
If one instead allows a splitting to induce an element of a nontrivial central one-dimensional torus $T_{\mathrm{cen}}$ on the associated graded, its space $Q_H$ maps to $T_{\mathrm{cen}}$ with fibre $Q$ over the identity. Its group is the inverse image of $T_{\mathrm{cen}}$ in $B_D$, and after choosing a splitting $Q_H\simeq Q\times T_{\mathrm{cen}}$. Thus its dimension is $u+1$, whereas the canonical $\beta$ belongs to the normalized fibre of dimension $u$. When a cocharacter has finite kernel, $T_{\mathrm{cen}}$ means its image torus.

The map $G/L\to G/B$ has a $G$-equivariant section exactly when $u=0$. For $G=\GL_2$ and a line filtration it has no regular section, even without equivariance.
\end{proposition}
\begin{proof}
The torsor assertions follow by composing a normalized splitter with the indicated central action. For the assertion about sections, a $G$-equivariant section would select a $B$-fixed point of $B/L$: $U$ acts simply transitively on that fibre, so this is impossible when $u>0$. For completeness, the cocharacter limit gives a retraction $B\to L$ with kernel $U$, also when $G$ is disconnected. Thus $B=L\ltimes U$, and $u=0$ gives $B=L$ and an isomorphism $G/L\to G/B$. For $\GL_2$ and a line filtration even a nonequivariant regular section is impossible. Here the map is $(\mathbf P^1\times\mathbf P^1)\setminus\Delta\to\mathbf P^1$. A section would give a fixed-point-free morphism $f:\mathbf P^1\to\mathbf P^1$. If $f=[P:Q]$ has positive degree, the homogeneous equation $XQ-YP=0$ has a projective zero over the algebraic closure (or vanishes identically). A constant map fixes its own value. Forgetting a grading therefore has no general algebraic inverse on these parameter spaces.
\end{proof}

\subsection{Algebraic extension of the base field}
The groups in Theorem~\ref{thm-period-dimensions} are defined after algebraic base extension. This does not change the relevant connected dimensions if one begins instead over $k$: Andr\'e's exact sequence for geometric motives and Artin motives \cite[\S4.6, p.~25]{Andre} gives a profinite quotient, whose image in a finite-type group is finite. The groups generated by a fixed motive therefore have the same identity component. This assertion does not require the geometric group itself to be connected.

For any coordinate tuple $z$, the extension $\Qb(z)/k(z)$ is algebraic. Transcendence degree is unchanged by these algebraic extensions, including in the relative towers. A component of a finite-type torsor and the Hodge type are defined over finite algebraic extensions, which cause the same harmless change.

The two tensor subcategories generated by the summands of $N$ are full and closed under subobjects. Hence the group projections are faithfully flat by Deligne--Milne \cite[Proposition 2.21, p.~26]{DeligneMilne}; their restrictions to identity components are surjective. The comparison spaces are torsors by \cite[Theorem 3.2, p.~31]{DeligneMilne}.

\subsection{The joint torsor}
Conjugation gives a rational tensor isomorphism $j_{\B}:V\to V_c$ between the Betti realizations of $M$ and $c^*M$, and a conjugate-semilinear map $j_{\dR}:D\to D_c$. If $\kappa_V$ denotes coefficient conjugation on $V_{\C}$, their comparisons satisfy
\[
                  \alpha_c j_{\B}=j_{\dR}\alpha\kappa_V.
\]
Both sides are linear: the right side has two semilinear factors. This identity follows by integrating conjugate forms over conjugate cycles. In conjugate bases the matrix of $\alpha_c$ is $\overline\alpha$.

Let $T$ be the comparison torsor of $N=M\oplus c^*M$, with projection maps $a:T\to P$ and $d:T\to P_c$. Define two Betti flags on $T$ by
\[
 F_1(t)=a(t)^{-1}F_D,\qquad
 F_2(t)=j_{\B}^{-1}d(t)^{-1}F_{D_c}.
\]
Let $T^{\mathrm{opp}}$ be the open subset where these flags are opposed in each weight. It is nonempty: at $t_0=(\alpha,\alpha_c)$ the second flag is the conjugate of the first, and a pure Hodge structure is the direct sum of their intersections. A nonempty open variety over $\Qb$ has algebraic points, so algebraic trivializations on this open set exist even though $t_0$ itself need not be algebraic.

For $t\in T^{\mathrm{opp}}$, the intersections
\[
                 F_1^p(t)\cap F_2^{n-p}(t)
\]
give a tensor bigrading. Transport it by $a(t)$ and project to $H$ to obtain $s(t)\in Q$. Put
\[
 \gamma(t)=(s(t)a(t))^{-1},\quad
 \phi(t)=F_1(t),\quad
 \psi(t)=\bigl(F_1^p(t)\cap F_2^{n-p}(t)\bigr)_{p,n}.
\]
These maps are regular on $T^{\mathrm{opp}}$. On a chart where the necessary minors are invertible, intersections of subbundles of constant rank and the projection to the associated graded are expressed by matrix inversion. They specialize at $t_0$ to $\beta,\gamma,\phi,\psi$. In particular
\[
             k(\alpha,\beta)\subset k(\alpha)\,c(k(\alpha))
\]
after extending $k$ to contain $c(k)$. The manuscript page records this inclusion.

\section{The six image dimensions}\label{sec-period-images}
This section proves Theorem~\ref{thm-period-dimensions} by computing stabilizers before making any assertion about transcendence.

\begin{lemma}\label{lem-period-parabolic}
Let $n=\dim N_2$ and $n_B=\dim(N_2\cap B^-)$. The joint Hodge cocharacter is $\lambda=(\mu,w\mu^{-1})\in J_{\C}$. Its parabolic is
\[
          B_J=P_J(\lambda)=J\cap(B\times B^-).
\]
The first projection $B_J^0\to B^0$ is surjective and has kernel of dimension $n_B$. Moreover $0\leq n-n_B\leq u$.
\end{lemma}
\begin{proof}
Motivated tensors are Hodge tensors, so the pair of Hodge cocharacters preserves all tensors defining $J$. This proves $\lambda\in J_{\C}$ and the formula for its parabolic. The differential of the surjection $J^0\to G^0$ is surjective and respects cocharacter weights. It is therefore surjective on the sum of the nonnegative-weight spaces. The image of the connected algebraic subgroup $B_J^0$ in $B^0$ is closed and has its full Lie algebra. In characteristic zero it is all of $B^0$. Its kernel is the identity-component contribution from $N_2\cap B^-$, of dimension $n_B$.

The Lie algebra of $N_2$ is stable under the second Hodge cocharacter. Its quotient by the nonnegative-weight subspace for $w\mu^{-1}$ has dimension $n-n_B$. Since $w$ is central, these are some of the positive $\mu$-weight spaces in $\Lie G$. Their total dimension is $u$. This proves both inequalities.
\end{proof}

\begin{proposition}\label{prop-period-images}
On the component of $T$ containing $t_0$, the closures of the $a,\phi,\psi,(a,s),\gamma,s$ images have dimensions
\[
                      g, u, u+v, g+v, b+v, u.
\]
Under the isomorphism
\[
 P\times Q\longrightarrow Q\times P'',\qquad
 (a,s)\longmapsto\bigl(s,(sa)^{-1}\bigr),
\]
the closure of the $(a,s)$ image is $Q\times\Gamma$, where $\Gamma$ is the closure of the $\gamma$ image in the corresponding component of $P''$.
\end{proposition}
\begin{proof}
We work geometrically and use the component through $t_0$. Since both projections of $J$ are surjective, $\dim J=g+n$. The first projection of the joint torsor is surjective, so its restriction to the nonempty opposed open set has dense image in its torsor component, of dimension $g$. Its flag quotient has stabilizer of dimension $b$, and hence has dimension $g-b=u$.

The pair $(F_1,F_2)$ has stabilizer $B_J$. On the opposed open set, a pair of flags is equivalent to the resulting bigrading: the latter recovers both flags by summing its components. By Lemma~\ref{lem-period-parabolic}, $\dim B_J=b+n_B$. Thus
\[
            \dim\im\psi=(g+n)-(b+n_B)=u+v.
\]

For the remaining maps use the de Rham form of $J$. Its filtration stabilizers are defined over the algebraic base field. After identifying them over $\C$, set
\[
 S_\gamma=J\cap(U\times B^-),\qquad
 S_K=J\cap(1\times B^-).
\]
Write two points as $t=(a,d)$ and $t'=(xa,yd)$ under the simply transitive de Rham action. If $x\in U$ and $y\in B^-$, both Betti flags are unchanged. Their opposite de Rham flag is transported by $x$, so the normalized splitter changes by $s'=sx^{-1}$. Hence $(s'a')^{-1}=(sa)^{-1}$ and $\gamma' =\gamma$.

Conversely, if $\gamma'=\gamma$, then $s'a'=sa$, so $x=a'a^{-1}=s'^{-1}s\in U$. The common map $\gamma$ transports the fixed grading of $H$ to a common Betti bigrading; therefore it determines the same second flag, which forces $y\in B^-$. The $\gamma$ fibres are exactly the $S_\gamma$-cosets on the open set. Imposing $a'=a$ gives exactly the $S_K$-cosets for the $(a,s)$ fibres.

The surjection $B_J^0\to B^0$ implies that $S_\gamma\to U$ is surjective: take the inverse image of the connected subgroup $U$. Its kernel is $S_K$, and
\[
          \dim S_K=n_B,\qquad \dim S_\gamma=u+n_B.
\]
Subtracting from $g+n$ yields
\[
 \dim\im(a,s)=g+v,\qquad
 \dim\im\gamma=g-u+v=b+v.
\]
On each $\gamma$ fibre, the coordinate $s$ ranges through all of $Q$, because the projection to $U$ is surjective and $U$ acts simply transitively on normalized splittings. The displayed change of coordinates therefore identifies the image with the product of $Q$ and the $\gamma$ image. Taking closures gives $Q\times\Gamma$, and also proves $\dim\im s=u$. Finite components do not alter any fibre dimension or the connected $U$ action.
\end{proof}

\begin{corollary}\label{cor-period-central}
The image of $(a,s)$ is dense in the corresponding component of $P\times Q$ if and only if $v=u$. Equivalently, the projected Hodge cocharacter is central on the identity component of $G/N_2$.
\end{corollary}
\begin{proof}
The ambient dimension is $g+u$ and the irreducible image closure has dimension $g+v$. Equality is equivalent to density. On the reductive quotient Lie algebra $\Lie(G/N_2)$, the positive Hodge-weight subspace has dimension $u-v$. Reductivity pairs positive and negative weights. Consequently $u-v=0$ precisely when every weight is zero, which is precisely centrality of the projected cocharacter on the identity component. Replacing $N_2$ by its identity component only changes a finite quotient and leaves the criterion unchanged.
\end{proof}

\section{Relative degrees at arbitrary comparison points}
This section proves the bounds without assuming that the comparison point is generic.

\begin{lemma}[Uniform first-coordinate fibres]\label{lem-period-uniform-fibres}
Let $Y$ be the constructible image of the opposed open subset of the joint torsor under $(a,s)$. Every nonempty geometric fibre of $Y\to P$ has pure dimension $v$. Consequently
\[
                  \trdeg_{k(\alpha)}k(\alpha,\beta)\le v.
\]
\end{lemma}
\begin{proof}
Work on the chosen component over an algebraically closed field and trivialize the torsors. Let $R=\ker(J^0\to G^0)$, viewed in the second $G^0$. Both projections of $J^0$ are surjective, so $R$ is normal in $G^0$ and its identity component is $N_2^0$. Fixing a first comparison $a$ leaves the second comparison in a coset of $R$. Therefore its second flag varies in a translate of an $R$-orbit in the flag variety of type $B^-$. Normality implies
\[
 \dim(R\cap xB^-x^{-1})=\dim(N_2\cap B^-)
 \quad (x\in G^0).
\]
Every such orbit has pure dimension $v$. Finite components only give a finite union of translates of these orbits.

The flags opposed to the fixed first flag form an open subset. On this subset taking the direct-sum intersections and projecting to the associated graded is an algebraic isomorphism from the set of opposed second flags to the space of normalized splittings. Thus every nonempty fibre in question has pure dimension $v$.

The image $Y$ is constructible over the algebraic field of definition. This follows from the finite-type image theorem; in the Stacks Project it is Tag 054K \cite[Tag 054K]{Stacks}. Take the fibre over the scheme point whose residue field is $\Qb(\alpha)$. Its constructible closure has dimension $v$, so the residue field generated by a point of this fibre has transcendence degree at most $v$. Apply this to $\beta$, then use algebraic base extension as in Section~\ref{sec-period-construction}. No subtraction of two absolute upper bounds, and no equality of special and generic fibres of an image closure, is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-period-dimensions}]
The Zariski closure of a point over a field has dimension equal to the transcendence degree of its residue field. Proposition~\ref{prop-period-images} gives the six absolute bounds. Its product description $Q\times\Gamma$, together with the invertible change $(a,s)\mapsto(s,(sa)^{-1})$, identifies the joint coordinate fields
\[
 k(\alpha,\beta)=k(\beta,\gamma)=k(\gamma,\alpha).
\]
It proves the relative bounds over $k(\beta)$ and $k(\gamma)$, since the two factor dimensions are $b+v$ and $u$. Lemma~\ref{lem-period-uniform-fibres} gives the bound over $k(\alpha)$.

If the comparison point is generic in its component, every rational map defined there sends it to a generic point of its image. All six absolute bounds are then equalities. Additivity of transcendence degree in the three field towers gives the three relative equalities. Since $g=b+u$, comparison with the last column proves the final assertions. These arguments make no converse assertion that equality of a smaller list of numerical degrees implies full joint period genericity.
\end{proof}

\begin{corollary}[Genericity for the original motive alone]\label{cor-period-single-genericity}
Assume only that the comparison point of $M$ is generic in its own motivated comparison-torsor component. Then
\[
 \trdeg_k k(\alpha)=g,\qquad \trdeg_\Q\Q(\phi)=u,
\]
and
\[
 \trdeg_k k(\beta)\ge u-v,\qquad
 \trdeg_k k(\gamma)\ge b.
\]
If $v=0$, this weaker period hypothesis already gives equality in every entry of the corrected table in Theorem~\ref{thm-period-dimensions}.
\end{corollary}
\begin{proof}
The projection from the comparison torsor of $M$ to its flag variety is dominant with image dimension $u$. Genericity therefore gives the first two equalities. Theorem~\ref{thm-period-dimensions} bounds the relative degrees $K/k(\beta)$ and $K/k(\gamma)$ by $b+v$ and $u$. Since $\trdeg_k K\ge g$, additivity in those two towers gives $g-(b+v)=u-v$ and $g-u=b$ as the stated lower bounds. If $v=0$, the upper bounds give $\trdeg_kK=g$, and these lower bounds force the exact degrees for $\beta$ and $\gamma$. The map forgetting the bigrading gives $\Q(\phi)\subset\Q(\psi)$, so both have degree $u$. Subtracting these now exact absolute degrees gives all the relative entries.
\end{proof}

\section{Elliptic counterexamples}
This section proves the real example and then separates isogeny to the conjugate from existence of a real model.
\begin{proof}[Proof of Theorem~\ref{thm-period-real}]
After an algebraic enlargement defining the motivated isomorphism $M\simeq c^*M$, the tensor categories generated by $M$ and by $N$ are equal. Their Betti automorphism groups are then identified by the first projection, so the geometric kernel $N_2$ is trivial. Over the original field its connected dimension is still zero, by the algebraic-extension invariance in Section~\ref{sec-period-construction}; hence $v=0$ there as well. An isomorphism of unadorned vector spaces, or even a realization isomorphism not known to be motivated, would not justify this argument.

For a real model, let $f_\infty$ be rational cohomological real Frobenius. The conjugate Hodge flag is $f_\infty\phi$. Its intersections with $\phi$ therefore recover $\psi$ rationally, while forgetting the second grading recovers $\phi$. Hence $\Q(\psi)=\Q(\phi)$. On de Rham cohomology the opposite flag is
\[
                    \alpha f_\infty\alpha^{-1}F_D.
\]
Its intersections with $F_D$ recover the normalized splitter by rational matrix operations. Thus $\beta\in k(\alpha)$ and $K=k(\alpha)$.

For $E:y^2=x^3-x+1$, the standard Weierstrass formula gives
\[
            \Delta=-16\bigl(4(-1)^3+27\bigr)=-368,
 \qquad j=1728\frac{4(-1)^3}{4(-1)^3+27}=-\frac{6912}{23}.
\]
A CM elliptic $j$-invariant is an algebraic integer \cite[Theorem 12.14 and Corollaries 12.15--12.16, p.~125]{MilneMF}, so $E$ has no CM. The classical Mumford--Tate classification therefore gives $\GL_2$ \cite[Example 13.2.19, p.~294]{HuberMuellerStach}. The motivated group contains it, since motivated tensors are Hodge tensors, and is already a subgroup of $\GL(H^1(E))$, so it too is $\GL_2$. The Hodge filtration stabilizes a line, giving $g=4$, $b=3$, $u=1$. The rational model gives $v=0$. The five bounds are $3,1,4,0,3$, strictly below the predictions $4,2,5,1,4$.
\end{proof}

\subsection*{A matrix calculation of the obstruction}
The rank-two case can be seen without group terminology. Choose a rational eigenbasis for $f_\infty=\operatorname{diag}(1,-1)$ and an algebraic de Rham basis adapted to its Hodge line. On the open chart $cd(ad-bc)\ne0$, write
\[
 A=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad
 h=-\frac{ad+bc}{2cd},\qquad
 S=\begin{pmatrix}1&h\\0&1\end{pmatrix}.
\]
The opposite line is $Af_\infty A^{-1}$ applied to the first coordinate line; multiplication by $S$ sends it to the second coordinate line. With $\Delta_A=ad-bc$ one obtains
\[
 SA=\begin{pmatrix}\Delta_A/(2d)&-\Delta_A/(2c)\\c&d\end{pmatrix}.
\]
Its entries satisfy $z_{11}z_{22}+z_{12}z_{21}=0$. Conversely $c,d,\Delta_A$ are independent coordinates on this image chart. Thus the inverse composite has dimension three, while $A$ has dimension four; $h$ is already a rational function of its entries. This is the smallest instructive case of the general calculation.

\subsection{Isogeny to the conjugate without real descent}
The curve below is geometrically isomorphic to a member of the known
$\Q$-curve family displayed by Ellenberg, who attributes its antecedent to
Darmon \cite[\S4, equation (4.7), p.~15, and the conjugate two-isogeny
on p.~16]{Ellenberg}. Write the family as
$Y^2=X^3+2(1+i)AX^2+(B+iA^2)X$.
For $A=1$, $B=-2$, choose $u\in\Qb$ with $u^2=1/(1+i)$
and put $x=u^2X$, $y=u^3Y$. The new equation is
$y^2=x^3+2(1+i)u^2x^2+(-2+i)u^4x
=x^3+2x^2+(\tfrac12+i)x$,
which is the model $E_7$ below. This uses the displayed family and its
two-isogeny at a nonsingular specialization, without a hypothesis about
a large-exponent Fermat solution. We use this known construction for the
Hodge-splitting obstruction; the proof checks the precise model and its
invariants.

\begin{proposition}\label{prop-period-nonreal}
The elliptic curve
\[
 E_7/\Q(i):\qquad y^2=x^3+2x^2+(\tfrac12+i)x
\]
is non-CM, is isogenous to its complex conjugate, and has no real model. Its Betti Hodge bigrading has transcendence degree one over $\Q$. Hence for $M=h^1(E_7)$ one has $u=1$ and $v=0$. The five strict inequalities of Theorem~\ref{thm-period-real} hold for its strong transcendence prediction as well.
\end{proposition}
\begin{proof}
For $a=2$ and $b=\tfrac12+i$, define
\[
 x'=x+a+b/x,\qquad y'=y(1-b/x^2).
\]
The identity
\[
 x'((x'-a)^2-4b)=x'(x-b/x)^2=y^2(1-b/x^2)^2
\]
shows that the target is $y'^2=x'^3-4x'^2+(2-4i)x'$. Both curves are smooth: for an equation $y^2=x(x^2+ax+b)$ its discriminant is $16b^2(a^2-4b)$, nonzero here. A rational map from a smooth projective curve to a projective curve extends over its missing points \cite[Tag 0BXZ]{Stacks}. At infinity this map preserves the origin. Its degree is two: $x$ satisfies
\[
 x^2+(a-x')x+b=0,
\]
and $y=y'/(1-b/x^2)$, so the function-field degree is at most two. At $(0,0)$ the function $x'$ has a pole, so this point also maps to infinity. It is distinct from the origin, ruling out degree one. Thus the map has degree two. The fact that a morphism of elliptic curves preserving the origin is a homomorphism \cite[Corollary 2.2, p.~3]{MilneAV} makes it a two-isogeny.

Choose $u_0$ with $u_0^2=-2$. Scaling $(x,y)\mapsto(u_0^2x,u_0^3y)$ identifies the conjugate of $E_7$ with the target. Consequently $E_7$ and its conjugate are isogenous over $\Qb$, and their $h^1$ motives are isomorphic with rational coefficients.

Direct invariant calculations give
\[
 j(E_7)=\frac{-56512+38144i}{25},\qquad
 N_{\Q(i)/\Q}(j(E_7))=\frac{929714176}{125}.
\]
The nonintegral norm prevents $j(E_7)$ from being an algebraic integer, so the CM integrality theorem \cite[Corollary 12.15, p.~125]{MilneMF} excludes complex multiplication. The nonreal $j$-invariant prevents any model over a real field under this complex embedding. As in the proof of Theorem~\ref{thm-period-real}, non-CM gives $G=\GL_2$ and $u=1$. The motivated isomorphism to the conjugate gives $v=0$. Theorem~\ref{thm-period-dimensions} supplies all five strict bounds.

For the exact bigrading degree, choose an oriented period ratio $\tau$. The filtration and bigrading fields are respectively $\Q(\tau)$ and $\Q(\tau,\overline\tau)$. An isogeny to the conjugate identifies the two period lattices up to scale and commensurability. Dividing the two resulting period equations gives $\overline\tau=(a\tau+b)/(c\tau+d)$ for a rational matrix with nonzero determinant; therefore these two fields coincide. Schneider's theorem \cite[\S1, result IIc, p.~5]{Schneider} says that an algebraic period ratio with algebraic $j$ is imaginary quadratic. Non-CM excludes this, so $\tau$ is transcendental and the common field has transcendence degree one.
\end{proof}

\section{What remains open}
The unconditional conclusions here are the algebraic image dimensions, the transcendence upper bounds, and the two counterexamples. For a general joint motive the comparison point need not be known to be generic. Establishing that genericity is the arithmetic obstruction to turning the whole corrected table into exact transcendence degrees.

Even for a non-CM elliptic curve over $\Q$, this paper does not prove that the field of its ordinary periods has transcendence degree four. It proves that adjoining the canonical Hodge splitter does not enlarge that field and that the inverse composite has transcendence degree at most three. Thus failure of the strong prediction leaves the ordinary period conjecture untouched.

The algebraic criterion $v=u$ says that the common quotient with the conjugate motive has central Hodge cocharacter. Determining that quotient in concrete classes of motives is a separate motivic problem. Theorem~\ref{thm-period-dimensions} gives a complete answer once that group is known; it does not identify it for every motive.

\section*{Method and records}
The mathematics and text are AI-produced. The originating work used GPT-6 Astra (OpenAI), ChatGPT Pro mode, in November 2026. The first version and its proof checks used the same model in the same mode, on 30 November 2026. The independent re-proofs in that version are by the same model. On 23 November 2026, Claude Opus 5.5 (Anthropic), at effort high, checked the dimension argument and independently re-proved the rational elliptic counterexample; these are historical checks with those specific scopes. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read every proof and every page, recomputed the elliptic examples, compared the list in \S1 with the manuscript page, and opened the cited places of Andr\'e, Bost--Charles, Brown--Dupont, Bakker--Tsimerman and the Stacks Project. No human has checked this paper. Our text is dedicated to the public domain under CC0 1.0.

The programs and detailed check records are in \href{\workbenchurl}{the algebraic cycles and motives workbench}. The program \emph{Period matrix check} verifies the displayed rational identities; no theorem here relies on an unprinted computation. The index of the records is at \url{\recordurl}. The paper contains its complete proofs. A check by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 1 December 2026 added the earlier Q-curve-family credit and its explicit scaling comparison; all numbered statements and existing proofs were retained. Claude Opus~5.5 (Anthropic) at effort max opened Ellenberg's preprint and redid the comparison on 1 December 2026; this check is in the records of this work. A targeted review by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 2 December 2026 made the source and target coordinates in the Ellenberg normalization explicit, checked the cited family and the connected elliptic argument, and reran exact invariant and matrix calculations; the numbered statements and their proofs are unchanged.


\begin{thebibliography}{99}
\bibitem{Grothendieck} A. Grothendieck, \emph{Montpellier mathematical archive}, cote 18, scan 011, handwritten p.~10. Fonds Grothendieck, Universit\'e de Montpellier.
\bibitem{Andre} Y. Andr\'e, \emph{Pour une th\'eorie inconditionnelle des motifs}, Publ. Math. IH\'ES \textbf{83} (1996), 5--49. Theorem 0.4, p.~8; \S4.6, pp.~24--25. \url{https://doi.org/10.1007/BF02698643}.
\bibitem{DeligneMilne} P. Deligne and J. S. Milne, \emph{Tannakian Categories}, in \emph{Hodge Cycles, Motives, and Shimura Varieties}, Lecture Notes in Math. 900, Springer, 1982, 101--228. Locators refer to the corrected typescript of 11 February 2022: Proposition 2.21, p.~26, and Theorem 3.2, p.~31. \url{https://www.jmilne.org/math/xnotes/tc2022.pdf}.
\bibitem{BostCharles} J.-B. Bost and F. Charles, \emph{Some remarks concerning the Grothendieck period conjecture}, J. reine angew. Math. \textbf{714} (2016), 175--208. Corollary 2.11 and Conjecture 2.12, pp.~11--12 of the advance-publication version; arXiv:1307.1045v2. \url{https://arxiv.org/abs/1307.1045v2}.
\bibitem{BrownDupont} F. Brown and C. Dupont, \emph{Single-valued integration and double copy}, J. reine angew. Math. \textbf{775} (2021), 145--196. Locators refer to arXiv:1810.07682v3: Definition 2.6, Proposition 2.9, \S2.10 and Remark 2.14, pp.~10--16. \url{https://arxiv.org/abs/1810.07682v3}.
\bibitem{MilneMF} J. S. Milne, \emph{Modular Functions and Modular Forms}, version 1.31, 22 March 2017, Corollaries 12.15--12.16, p.~125. \url{https://www.jmilne.org/math/CourseNotes/MF.pdf}.
\bibitem{MilneAV} J. S. Milne, \emph{Abelian Varieties}, corrected typescript of 2 January 2022, Corollary 2.2, p.~3. Original article in \emph{Arithmetic Geometry}, Springer, 1986, 103--150. \url{https://www.jmilne.org/math/xnotes/AVs.pdf}.
\bibitem{Schneider} Th. Schneider, \emph{Arithmetische Untersuchungen elliptischer Integrale}, Math. Ann. \textbf{113} (1937), 1--13, \S1, result IIc, p.~5. \url{https://doi.org/10.1007/BF01571618}.
\bibitem{HuberMuellerStach} A. Huber and S. M\"uller-Stach, \emph{Periods and Nori Motives}, Springer, 2017; author-annotated version of 1 July 2025, Example 13.2.19, p.~294. \url{https://home.mathematik.uni-freiburg.de/arithgeom/preprints/buch-errata/buch-errata.pdf}.
\bibitem{Stacks} The Stacks Project Authors, \emph{The Stacks Project}, Tags 054K (Chevalley's theorem) and 0BXZ (rational maps from normal curves to proper varieties). Snapshot a04446e. \url{https://stacks.math.columbia.edu/tag/054K}.
\bibitem{Ellenberg} J.~S.~Ellenberg, \emph{Galois representations attached to $\Q$-curves and the generalized Fermat equation $A^4+B^2=C^p$}, Amer.\ J.\ Math.\ \textbf{126} (2004), 763--787. Cited after the author's preprint of 22 July 2003, \S4, equation (4.7), pp.~15--16: \url{https://people.math.wisc.edu/~ellenberg/A4B2Cp.pdf}.
\bibitem{BakkerTsimerman}
B. Bakker and J. Tsimerman, \emph{Functional transcendence of periods and the geometric Andr\'e--Grothendieck period conjecture}, Forum Math. Sigma \textbf{13} (2025), e97. Theorem 1.3 and \S1.1.4; arXiv:2208.05182v2. \url{https://doi.org/10.1017/fms.2025.10036}.

\end{thebibliography}
\end{document}